\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-seventh paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\CM}{\mathrm{CM}}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\coef}[1]{[#1]}
\hypersetup{pdftitle={CGI 57 — Why Twelve Is the Sharp Derivative Order for Real Powers of Completely Monotone Functions}}
\title[CGI 57 --- Real powers of completely monotone functions]{CGI 57 --- Why Twelve Is the Sharp Derivative Order\\
for Real Powers of Completely Monotone Functions}
\begin{document}
\begin{abstract}
For every completely monotone function \(f\) on \((0,\infty)\)
and every real \(\lambda\ge1\), the first twelve derivatives of
\(f^\lambda\) have alternating weak signs. The uniform order
twelve is optimal. Van Haeringen established the signs through
order seven and the obstruction at order thirteen.
We prove the remaining five signs by reducing the twelfth one
to a homogeneous moment polynomial. A finite integer calculation
certifies positivity on the whole nonnegative orthant.
We give a deterministic construction of all required bounds
and a separate verification by interpolation at integer powers.
As an application we prove optimality of a family of discrete
\(p\)-Hardy--Rellich--Birman weights for \(p\ge2\) and orders
\(1\le\ell\le12\).
\end{abstract}
\maketitle

\section{The sharp uniform order}

Let \(f(x)=1+\ee^{-x}\) and \(g(x)=f(x)^{6/5}\).
Every odd derivative of \(f\) is negative and every even derivative
is positive. At \(x_0=\log 2\), two consecutive derivatives of
\(g\) are both positive.
\[
 \frac{g^{(12)}(x_0)}{g(x_0)}
 =\frac{1220359909172}{533935546875}>0,\qquad
 \frac{g^{(13)}(x_0)}{g(x_0)}
 =\frac{1041612366764}{296630859375}>0 .
\]
The thirteenth derivative therefore violates the sign rule. We show that it cannot occur earlier for any completely
monotone function raised to any real power at least one.

Write \(\CM_N\) for the functions \(f\in C^N(0,\infty)\)
satisfying
\[
 (-1)^j f^{(j)}(x)\ge0\qquad(x>0,\ 0\le j\le N).
\]
The completely monotone functions form the intersection
\(\CM=\bigcap_N\CM_N\).
Positive integer powers preserve \(\CM\) by the product rule.
For real powers, the coefficients in the chain rule change sign.

\begin{thm}[Computer-assisted]\label{main}
If \(f\in\CM\) and \(\lambda\ge1\) is real, then
\(f^\lambda\in\CM_{12}\). For \(f(x)=1+\ee^{-x}\) and
\(\lambda=6/5\) the thirteenth sign fails at \(x=\log 2\).
\end{thm}

Van Haeringen \cite{vH} proved the universal assertion through
order seven and its failure for every order at least thirteen.
The order-seven result is also recorded in
\cite[Lemma~5.3(2)]{SW}. The new range in Theorem~\ref{main} is
\(8\le N\le12\). The hypotheses require the original function
to be completely monotone to all orders. The conclusion concerns
a bound uniform over the exponent as well as the function.
Section~\ref{discrete} applies the five additional signs to a
family of discrete inequalities.

Let \(T\ge0\) be a random variable with a finite twelfth moment,
and write \(m_j=\E T^j\), \(m_0=1\). Set
\begin{equation}\label{Q}
 F(z)=\sum_{j=0}^{12}\frac{m_j z^j}{j!},
 \qquad Q_n(v)=n!\coef{z^n}F(z)^{1+v}
 \quad(0\le n\le12).
\end{equation}
Here and below real powers of a series with constant coefficient
one use the formal binomial expansion.

\begin{prop}[Moment inequality]\label{moment}
For every such \(T\) and every real \(v\ge0\), \(Q_{12}(v)\ge0\).
\end{prop}

We first deduce the theorem from the proposition. Sections~2--5
prove the proposition, with the finite calculation in
Sections~\ref{boxes}--\ref{check}.

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{moment}]
For \(f\ne0\), Bernstein's theorem \cite[Theorem~1.4]{SSV}
gives a positive measure \(\mu\) on \([0,\infty)\) with
\(f(x)=\int\ee^{-xt}\dd\mu(t)>0\). For fixed \(x>0\) take the
law of \(T\) to be \(\ee^{-xt}\dd\mu(t)/f(x)\). All moments
exist since \(t^j\ee^{-xt}\le C_{j,x}\ee^{-xt/2}\). Then
\(m_j=(-1)^j f^{(j)}(x)/f(x)\). The Taylor polynomial of
\(f(x-z)/f(x)\) through degree twelve is \(F(z)\), so for
\(g=f^\lambda,\ v=\lambda-1\) we have
\begin{equation}\label{jet}
 \frac{(-1)^n g^{(n)}(x)}{g(x)}=Q_n(v).
\end{equation}

Proposition~\ref{moment} proves the sign at order twelve.
If \((-1)^{j+1}g^{(j+1)}\ge0\), then \((-1)^jg^{(j)}\) is
nonincreasing. A negative value forces it to stay below a
strictly negative constant thereafter. For \(j\ge1\), Taylor's
formula with integral remainder would then force growth in
absolute value of order at least \(x^j\) at infinity. This
contradicts boundedness of \(g\) on every interval \([a,\infty)\),
\(a>0\). Descending induction proves the remaining signs.
The zero function satisfies all the assertions about preservation.

For sharpness the normalized series at \(x=\log2\) for
\(f(x)=1+\ee^{-x}\) is \((2+\ee^z)/3\).
Let \(\left\{\begin{smallmatrix}n\\k\end{smallmatrix}\right\}\)
denote a Stirling number of the second kind and write
\(\fall{u}{k}=u(u-1)\cdots(u-k+1)\).
For \(g=f^{6/5}\) and \(x_0=\log2\), the binomial expansion gives
\begin{equation}\label{13}
 \frac{(-1)^n g^{(n)}(x_0)}{g(x_0)}
 =n!\coef{z^n}\left(1+\frac{\ee^z-1}{3}\right)^{6/5}
 =\sum_{k=1}^{n}\left\{\begin{matrix}n\\k\end{matrix}\right\}
 \frac{\fall{(6/5)}{k}}{3^k}
 \qquad(n\ge1).
\end{equation}
Substitution of \(n=12,13\) gives the two positive ordinary
derivative ratios on the first page. The signed ratio at order
thirteen is therefore negative.
\end{proof}

\section{Nonnegative coordinates for the moments}

In Proposition~\ref{moment} it suffices to consider a finitely
supported law. Indeed
\(T_m=\lfloor m\min(T,m)\rfloor/m\) converges pointwise to \(T\)
and \(0\le T_m\le T\).
All the required moments converge by dominated convergence, and
\(Q_{12}\) is polynomial in them.

For a finitely supported law, multiply \(\sqrt T\) by an independent
uniform sign and call the resulting variable \(S\).
In the space of functions on its support, orthonormalize
\(1,s,s^2,\ldots\) up to the dimension of the space.
Multiplication by \(s\) has a real symmetric tridiagonal matrix \(J\)
in this basis, since it increases degree by at most one.
Symmetry of the law gives alternating parity of the orthogonal
polynomials and hence a zero diagonal. Set
\(q_i=J_{i-1,i}^2\), using zero-based matrix indices and
padding by zeros. We have
\[
 m_n=\E S^{2n}=(J^{2n})_{00}.
\]

Each contributing path of length \(2n\) starts and ends at zero,
stays nonnegative and takes steps of size one. Each edge is crossed
equally often in either direction. Write \(c_i\) for the number
of upward crossings between levels \(i-1\) and \(i\). The nonzero
\(c_i\) form a composition of \(n\), giving the weighted path formula
\begin{equation}\label{path}
 m_n=\sum_{\substack{c_1+\cdots+c_d=n\\c_i\ge1}}
 \prod_{i=1}^{d-1}\binom{c_i+c_{i+1}-1}{c_{i+1}}
 \prod_{i=1}^d q_i^{c_i}.
\end{equation}
Indeed the \(c_{i+1}\) excursions up from level \(i\) are distributed
in order among the \(c_i\) visits from below by a weak composition.
These choices at successive levels reconstruct the path.
This is the usual path description of Stieltjes fractions
\cite{Fla}.

Each \(m_n\) is homogeneous of degree \(n\). Every monomial
of \(Q_n\) for \(n>0\) uses an initial interval of the variables
\(q_1,\ldots,q_n\). Differentiating \(F^{1+v}\) formally gives
\begin{equation}\label{recur}
 Q_0=1,\qquad Q_n=\sum_{j=1}^n
 \left((1+v)\binom{n-1}{j-1}-\binom{n-1}{j}\right)m_j Q_{n-j}.
\end{equation}
In particular \(Q_n\) is homogeneous of degree \(n\) in \(q\)
and has degree at most \(n\) in \(v\), with integer coefficients.
For example \(m_3=q_1(q_1+q_2)^2+q_1q_2q_3\), and
for \(\lambda=1+v\),
\[
 Q_3=\lambda^3q_1^3+\lambda(3\lambda-1)q_1^2q_2
        +\lambda q_1q_2^2+\lambda q_1q_2q_3 .
\]
Our task is to prove \(Q_{12}(v)\ge0\) for all nonnegative
\(v,q_1,\ldots,q_{12}\). This is sufficient even without a converse
description of the moment coordinates.

\section{Two bounded variables}\label{boxes}

The coefficients of \(Q_{12}(v)\), expanded in \(v\) and \(q\),
include 282 negative entries. One is visible with only two variables.
Set \(q_i=0\) for \(i\ge3\), and put \(r=q_1+q_2>0\).
Then \(m_n=q_1r^{n-1}\) for \(n>0\), so through order twelve
\(F(z)=1+(q_1/r)(\ee^{rz}-1)\). Writing \(S(n,k)\) for Stirling
numbers of the second kind gives
\[
 [v q_1^3q_2^9]Q_{12}
 =\binom{11}{2}+10S(12,2)-S(12,3)
 =55+20\,470-86\,526=-66\,001.
\]
Only \(k=1,2,3\) in the binomial expansion can contribute.

Substituting \(v=1+w\) makes
every coefficient nonnegative, as verified in Section~\ref{check}.
It remains to treat \(0\le v\le1\).

If \(q_1=0\), then \(Q_{12}=0\). Otherwise divide every \(q_i\)
by \(\max(q_1,q_2)\), using homogeneity, and divide the resulting
polynomial by the positive normalized \(q_1\).
This gives two polynomials in \(v,s,q_3,\ldots,q_{12}\),
obtained from \(Q_{12}/q_1\) by
\[
 (q_1,q_2)=(s,1)\quad\text{or}\quad(1,s),\qquad 0\le s\le1.
\]
Their respective degrees in \(v\) and \(s\) are bounded by
\(12\) and \(11\). We include the limiting case \(s=0\) in both.

Use the following lists of consecutive endpoints, with \(S_0\)
for the first choice and \(S_1\) for the second.
\begin{align*}
 V&=(0,\tfrac1{20},\tfrac1{12},\tfrac1{10},\tfrac18,
                 \tfrac16,\tfrac14,\tfrac12,1),\\
 S_0&=(0,\tfrac1{20},\tfrac1{14},\tfrac1{12},\tfrac1{11},
 \tfrac1{10},\tfrac19,\tfrac18,\tfrac16,\tfrac14,\tfrac12,
 \tfrac35,\tfrac23,\tfrac34,1),\\
 S_1&=(0,\tfrac14,\tfrac12,\tfrac34,1).
\end{align*}
For consecutive reduced fractions \(a/b<c/d\), define the
linear operation on polynomials of degree at most \(D\) by
\begin{equation}\label{subst}
 u^i\longmapsto(a+cy)^i(b+dy)^{D-i}.
\end{equation}
It substitutes \(u=(a+cy)/(b+dy)\) and multiplies by a positive
denominator for \(y\ge0\). The right endpoint follows by continuity.
Apply \eqref{subst} independently in \(v,s\) with \(D=12,11\)
and variables \(y,z\), respectively.
Each of the \(8(14+4)=144\) rectangles now has a polynomial
\begin{equation}\label{block}
 \sum_{r=0}^{12}\sum_{h=0}^{11}y^rz^h
 B_{rh}(q_3,\ldots,q_{12}).
\end{equation}
The following test verifies each of the \(22\,464\) polynomials
\(B_{rh}\) on the whole orthant.

\section{Eliminating the remaining variables}\label{test}

Index monomials by finite words of positive integers, writing
\(q^w=q_3^{w_1}\cdots q_{2+\ell}^{w_\ell}\) for a word \(w\)
of length \(\ell\) and \(q^\varnothing=1\).
All monomials in \eqref{block} have this form and degree at most ten.
For a current coefficient table \(B\) write \(B[w]\) for the
coefficient, with missing entries interpreted as zero.

\begin{lem}\label{elim}
Fix \(w\) and gather all its immediate extensions into
\(q^w P(t)\), where
\[
 t=q_{3+\ell},\qquad P(t)=\sum_{i=1}^m a_i t^i,\quad
 a_i=B[(w,i)] .
\]
If \(P(t)+C\ge0\) for \(t\ge0\), deleting those extensions and
replacing \(B[w]\) by \(B[w]-C\) gives a lower bound for the
current polynomial on the nonnegative orthant.
\end{lem}
\begin{proof}
The old polynomial minus the new one is \(q^w(P(t)+C)\).
\end{proof}

For example, if \(P(t)=t^2-2t\), the two substitutions
\(t=1+y\) and \(t=y/(1+y)\) give \(y^2\) and
\(1/(1+y)^2\) for \(P(t)+1\). The three terms
\(q^w(3-2t+t^2)\) can therefore be replaced by \(2q^w\).

Here is the integer rule used in every step. For a split
\(\tau=p/q=2^j\), \(p,q\) positive and relatively prime,
write \(H_0=0,\ H_i=a_i p^i q^{m-i}\) for \(1\le i\le m\). Compute
\begin{equation}\label{coeff}
 L_h=\sum_{i=0}^h \binom{m-i}{h-i}H_i,\qquad
 U_h=\sum_{i=h}^m\binom{i}{h}H_i
 \quad (0\le h\le m).
\end{equation}
The coefficients in increasing powers of \(y\) of
\[
 q^m(1+y)^m\bigl[P(\tau y/(1+y))+C\bigr],
 \qquad q^m\bigl[P(\tau(1+y))+C\bigr]
\]
are \(L_h+Cq^m\binom mh\) and \(U_h+Cq^m\mathbf1_{h=0}\),
respectively. These two polynomials test \(0\le t<\tau\)
and \(t\ge\tau\). Discard \(j\) if some \(U_h<0\) for \(h\ge1\).
Otherwise set
\begin{equation}\label{charge}
 C_j=\max_{0\le h\le m}
 \left\lceil\frac{-L_h}{q^m\binom mh}\right\rceil .
\end{equation}
This is nonnegative since \(L_0=0\), and \(U_0=L_m\).
Hence every remaining \(j\) gives a valid integer bound.

\begin{prop}[Finite calculation]\label{finite}
All coefficients of \(Q_{12}(1+w)\) are nonnegative.
For every table in \eqref{block}, the following procedure finishes
with all coefficients nonnegative.
\begin{enumerate}
\item For lengths \(d=10,9,\ldots,1\), find the distinct prefixes
\(w\) of length \(d-1\) for which some current \(B[(w,i)]<0\).
Use lexicographic order within each length.
\item For each such prefix take all its current immediate extensions,
including positive coefficients. Use the largest \(i\) with
\(B[(w,i)]\ne0\) for \(m\). Compute \eqref{coeff}--\eqref{charge}
for \(-7\le j\le7\). Require a surviving \(j\), take the
lexicographically least pair \((C_j,j)\) and apply
Lemma~\ref{elim} with \(C=C_j\).
\item Test all remaining coefficients, including \(B[\varnothing]\).
\end{enumerate}
\end{prop}

\section{Verification of the finite calculation}\label{check}

\begin{proof}[Computer-assisted proof of Proposition~\ref{finite}]
The following recurrences and loop ranges specify the calculation
without a supplied table of bounds. The file \texttt{standalone.py}
implements them with integers and rational endpoints.

For the moments use \(M_0(q)=1\) and
\begin{equation}\label{dyck}
 M_n(q)=q_1\sum_{i=0}^{n-1}
 M_i(q_2,q_3,\ldots)\,M_{n-1-i}(q_1,q_2,\ldots).
\end{equation}
This splits a path at its first return and yields \(M_n=m_n\).
Store a monomial by its exponent word, adding words componentwise
with zero padding under multiplication.
Starting with \(A_n^{(1)}=M_n\), form for \(1\le l\le12\),
\(0\le n\le12\),
\[
 A_n^{(l+1)}=\sum_{i=0}^n\binom ni A_i^{(l)}M_{n-i}.
\]
Thus \(A_{12}^{(l)}=Q_{12}(l-1)\) for \(1\le l\le13\).
For each word interpolate its coefficient using
\[
 Q_{12}(v)=\sum_{i=0}^{12}\frac{\fall{v}{i}}{i!}
       \Delta^i Q_{12}(0),
 \qquad \Delta Q(v)=Q(v+1)-Q(v).
\]
The degree bound makes this an identity. Multiplication by \(12!\)
clears all denominators, and division back is checked to be exact.

For every coefficient polynomial \(\sum_i a_i v^i\) obtained this
way test \(\sum_{i\ge h}\binom ih a_i\ge0\) for \(0\le h\le12\).
All these tests pass. For the remaining range apply \eqref{subst}
to this same list. More explicitly, for a term \(a_i v^i q^c\)
put \(e=c_1-1\) in the first chart and \(e=c_2\) in the second,
taking \(c_2=0\) if absent. Let \(T_D(h,i)\) denote the coefficient
of degree \(h\) in \eqref{subst} for the interval being used.
Add
\[
 a_i T_{12}(r,i)T_{11}(h,e)
 \quad\text{to the entry indexed by }(c_3,c_4,\ldots)
 \text{ in }B_{rh}.
\]
For each interval pair, loop over all \(13\cdot12\) choices of
\(r,h\). Apply the procedure in Proposition~\ref{finite} to each table.
Both transformed coefficient lists are rechecked at every
selected split. The calculation gives the following counts.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Exponent words in \(Q_{12}\) & \(2\,048\)\\
Negative coefficients before the shift & \(282\)\\
Negative coefficients after the shift & \(0\)\\
Tables with no negative coefficient initially & \(12\,250\)\\
Tables requiring elimination & \(10\,214\)\\
Applications of Lemma~\ref{elim} & \(57\,850\)\\
Coefficients in the two lists at the selected splits & \(930\,898\)\\
Failed splits after selection or negative final entries & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
Every table is built before elimination. At a fixed length the
sets of immediate extensions are disjoint, and shorter words are
processed only after all deductions from longer words. Thus no
coefficient is used twice.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{moment}]
For \(v\ge1\) use the shift in Proposition~\ref{finite}.
For \(0\le v\le1\), each application of Lemma~\ref{elim} decreases
the coefficient polynomial pointwise or leaves it unchanged. The final
polynomial is nonnegative, so each original \(B_{rh}\) is
nonnegative. Equations~\eqref{subst} and \eqref{block} and the
positive normalization in Section~\ref{boxes} now give
\(Q_{12}(v)\ge0\). The approximation in Section~2 removes the
finite support hypothesis.
\end{proof}

\goodbreak
\subsection*{Independent reconstruction}
The companion file \texttt{generate.py} uses \eqref{path}
and \eqref{recur} to generate the list of bounds.
The verifier \texttt{verify.py} reconstructs the moment polynomials
by taking individual up and down steps. It starts at height zero,
multiplies by \(q_i\) on an up step to height \(i\), and retains
only paths returning to zero at step \(2n\). It then computes
\[
 B_{0,0}=1,\qquad B_{n,k}=\sum_{j=1}^{n-k+1}
 \binom{n-1}{j-1}m_j B_{n-j,k-1},\qquad
 Q_n(v)=\sum_{k=1}^n\fall{(1+v)}{k}B_{n,k}
\]
with the other boundary entries zero. The first recurrence sorts
set partitions by the block containing the first label. The second
is the binomial expansion in \eqref{Q}. These \(B_{n,k}\) are
partial Bell polynomials, distinct from the tables in \eqref{block}.
The verifier reconstructs all tables, checks every proposed
bound from its current coefficients, and checks all remainders.
It also rejects a deleted necessary group of bounds and an
insufficient replacement for a positive \(C\).

\section{An application to discrete weights}\label{discrete}

We apply Theorem~\ref{main} to the second family of weights in
\v Stampach and Waclawek \cite[Eqns.~(2.16)--(2.17)]{SW}.
Their Theorem~5.1(ii) treats \(3\le\ell\le7\) and real \(p>2\).
The derivative bound extends that argument to orders eight through
twelve. Strict positivity of the differences also yields the full
non-attainment property in \cite[Definition~2.2]{SW}.

Write \(D u(x)=u(x+1)-u(x)\) and \(\nabla u_n=u_n-u_{n-1}\).
For \(x\ge0\) put
\[
 G(x)=x^{1-1/p}\prod_{j=1}^{\ell-1}(x-j),\qquad
 h=D^\ell G,\qquad H=h^{p-1}.
\]
Extend the sequence \(G(n)\) by zero for \(n<0\).
For \(n\ge\ell\) define
\[
 \widetilde\rho_n=
 \frac{(-1)^\ell D^\ell H(n-\ell)}{G(n)^{p-1}} .
\]

\begin{cor}\label{weights}
Let \(1\le\ell\le12\) be an integer and \(p\ge2\) be real.
Then \(\widetilde\rho_n>0\) for \(n\ge\ell\), and
\[
 \sum_{n=\ell}^\infty |\nabla^\ell u_n|^p
 \ge \sum_{n=\ell}^\infty \widetilde\rho_n |u_n|^p
\]
for every finitely supported complex sequence vanishing below
\(\ell\). The weight is critical, non-attainable and optimal near
infinity in the sense of \cite[Definition~2.2]{SW}.
\end{cor}

\begin{proof}
By \cite[Lemma~5.2 and its proof]{SW}, \(h\) is completely monotone,
positive and strictly decreasing on \((0,\infty)\).
It extends continuously to zero with \(h(0)=G(\ell)>0\).
Since \(p-1\ge1\), Theorem~\ref{main} gives \(H\in\CM_{12}\).
The function \(H\) is real analytic on \((0,\infty)\) by its formula.
It is strictly decreasing and bounded at infinity. Thus no derivative
of positive order can vanish identically on an open interval,
since \(H\) would then be a polynomial and hence constant.

For \(1\le k\le\ell\) and \(x>0\), repeated integration gives
\[
 (-1)^k D^k H(x)=\int_{[0,1]^k}(-1)^k
 H^{(k)}(x+t_1+\cdots+t_k)\,\dd t_1\cdots\dd t_k .
\]
The integrand is nonnegative. Its integral over
\([1/4,3/4]^k\) is strictly positive even at \(x=0\), since
the derivative cannot vanish throughout an interval.
This restricted integral is continuous down to zero.
Taking \(x\downarrow0\) in the lower bound and using continuity
of the finite difference gives \((-1)^k D^kH(x)>0\) for every
\(x\ge0\).

For \(n\ge\ell\), \(\nabla^\ell G(n)=h(n-\ell)>0\).
Thus for \(0\le j<\ell\), \(k=\ell-j\), the operator of
\cite[Eq.~(2.3)]{SW} satisfies
\[
 \bigl(-\Delta_p^{(k)}\nabla^j G\bigr)_n
 =(-1)^k D^k H(n-\ell)>0 .
\]
These are (A2) and strict (A3) of \cite{SW}.
Proposition~5.4(1) there gives (A1) and (A4) for every
\(\ell\ge1\) and \(p>1\). Their Theorem~2.8 proves the claim.
\end{proof}

The sharpness example in Section~1 concerns general completely
monotone functions. It gives no upper bound on the orders for
which this particular family of weights is optimal.

\subsection*{Reproducibility}
Run \texttt{python3 anc/run.py} from the extracted source directory.
The file \texttt{anc/verification.txt} records the exact computations,
including the two derivative ratios, the independent reconstruction,
the negative controls and a byte-for-byte comparison with the supplied
integer certificate. The proof of Corollary~\ref{weights} is analytic
given Theorem~\ref{main}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening example and the inclusion of an application to discrete inequalities.

OpenAI's ChatGPT and Codex assisted with the mathematical development, proof review, comparison with earlier work, certificate construction, verification programs and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}